\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=29mm,top=30mm,bottom=29mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp reciprocal zero gap for extended Bessel-Turan expressions},pdfauthor={Mingon Kim}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\operatorname{Re}}
\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac12}
\newcommand{\NZ}{\cite{NZ}}
\newcommand{\pg}[1]{\section{#1}}
\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[The sharp reciprocal zero gap]{The sharp reciprocal zero gap for extended Bessel--Tur\'an expressions}
\author{Mingon Kim}
\address{Independent researcher, Busan, Republic of Korea}
\urladdr{\url{https://orcid.org/0009-0004-3573-9929}}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
Newton and Zeng asked for the best lower bound on the distance from the
imaginary axis to a zero of a reciprocal extended Bessel--Tur\'an polynomial.
We prove that the infimum is the reciprocal of the square root of two.
Every finite polynomial satisfies a strict inequality.
For a nonreal zero near the axis, a local maximum of a sum of Poisson kernels
would force the logarithmic curvature of a positive Wronskian to exceed a bound
obtained from its coefficients. For real zeros we use a product formula for
Taylor coefficients. We identify the only starting index that can approach
the infimum and compute the first correction to the extreme zero.
\end{abstract}
\maketitle

\section{The question and the result}
Chasse, Grabarek and Visontai \cite[Conjecture~4.5]{CGV} conjectured weak
Hurwitz stability for the extended Tur\'an expressions of the Bessel polynomials
of Krall and Frink \cite{KF}. Newton and Zeng \cite[Theorem~1.1]{NZ}
proved the conjecture and obtained a uniform disk containing all nonzero
zeros. We determine the optimal disk in this family.

For integers $m,r\ge0$, write $N=m+r$, $d=2m+r$, and use the following notation from \NZ.
\begin{align*}
Y_n(x)&=\sum_{k=0}^n\frac{(n+k)!}{2^k k!(n-k)!}\,x^k,\\
B_{m,r}(x)&=\sum_{j=0}^{2r}\frac{(-1)^j}{j!(2r-j)!}Y_{m+j}(x)Y_{m+2r-j}(x),\\
P_{m,r}(w)&=r!\,w^{2N} B_{m,r}(1/w).
\end{align*}
For $r\ge1$, the factor $(-1)^r$ relating $B_{m,r}$ to the convention of
\cite[Eq.~(14)]{CGV} does not affect the zeros. The polynomial $P_{m,r}$ is monic of degree $d$, with $P_{m,r}(0)>0$.
Newton and Zeng proved $\R\alpha<-1/2$ for every zero $\alpha$ of $P_{m,r}$.
Their fixed-$m$ limit gives $1/2\le c_*\le1/\sqrt 2$ in \cite[Theorem~6.2 and Eq.~(6.3)]{NZ}, where
\[
 c_*=\inf\{-\R\alpha:P_{m,r}(\alpha)=0,\ m,r\ge0,\ d\ge1\}.
\]
\begin{thm}\label{main}
Every zero of every $P_{m,r}$ satisfies $\R\alpha<-1/\sqrt2$, and
$c_*=1/\sqrt2$. Equivalently, all nonzero zeros $x$ of $B_{m,r}$ satisfy
\[
             |x+1/\sqrt2|<1/\sqrt2 .
\]
If $m\ne1$, then in fact $\R\alpha<-71/100$. For $m=1$ and all sufficiently
large $N=r+1$, the rightmost zero is real and simple, and equals
\[
 -\frac{1}{\sqrt2}\left(1+\frac{1}{16N}+O(N^{-2})\right).
\]
\end{thm}
\noindent
The disk follows by substituting $\alpha=1/x$. Its radius is best possible among
disks tangent to the imaginary axis at the origin with center on the negative real axis.
The argument uses the positive Wronskian of \NZ. The appendix derives the
needed identities and stability for completeness.

\pg{An upper bound for the Wronskian curvature}
Write $P=P_{m,r}$ and use primes on polynomials for derivatives in their own
argument. By Theorems 1.1 and 1.2 of \NZ, the zeros lie in the open left
half-plane, and for real $y$,
\begin{equation}\label{eq:W}
 W(y):=y^{2m}S(y^2)
 = |P(iy)|^2\left(1-\tfrac12\R\frac{P'(iy)}{P(iy)}\right),
\quad
 S(z)=\sum_{k=0}^N\frac{(N+k)!}{(N-k)!}\frac{(r+\half)_k}{k!}z^{N-k}.
\end{equation}
Here $(b)_k=b(b+1)\cdots(b+k-1)$, with $(b)_0=1$.
Thus $\R(P'/P)(iy)\le2$. The key additional information is an upper bound
on the second derivative of the logarithm of the explicit left side of \eqref{eq:W}.

\begin{lem}\label{curv}
If $r\ge1$ and $N\ge2$, then $(\log W)''(y)\le1$ wherever $W(y)>0$.
\end{lem}
\begin{proof}
Write $S(z)=\sum_{j=0}^N c_j z^j$. Put $\beta=r-\half>0$ and
\[
 \lambda_j=\frac{(j+1)c_{j+1}}{c_j}
 =\frac{N-j}{(2N-j)(N-j+\beta)}\qquad(0\le j\le N),
\]
where $c_{N+1}=0$. For $N\ge3$ and $j<N$ this is at most $1/(2N-j)\le1/(N+1)$.
For $N=2$ the three entries are bounded by $1/5,2/9,0$, respectively.
Consequently $\lambda_j\le1/4$ in every case.

For $z=y^2>0$ give $J$ the probability mass function
$\Pr(J=j)=c_j z^j/S(z)$. Then $S'(z)/S(z)=\E\lambda_J$.
Differentiation of the normalized weights gives
$z\,\dd(\E\lambda_J)/\dd z=\Cov(J,\lambda_J)$. In particular
\begin{equation}\label{eq:cov}
 \frac{\dd^2}{\dd y^2}\log S(y^2)
   =2\E\lambda_J+4\Cov(J,\lambda_J).
\end{equation}
To bound the covariance, split
\[
 \lambda_j=p_j-e_j,\qquad p_j=\frac1{2N-j},\qquad
 e_j=\frac{\beta}{(2N-j)(N-j+\beta)} .
\]
Since $e_j$ increases with $j$, $\Cov(J,e_J)\ge0$, as seen by taking half
the expectation of $(J-J')(e_J-e_{J'})$ for an independent copy $J'$.
For variables of ranges $L_1,L_2$ the absolute covariance is at most
$L_1L_2/4$ by Cauchy--Schwarz and the variance bound obtained by centering
at the midpoint of each range. Hence
\[
 \Cov(J,\lambda_J)\le\Cov(J,p_J)
 \le \frac{N}{4}\left(\frac1N-\frac1{2N}\right)=\frac18.
\]
Equation \eqref{eq:cov} gives at most $1$. The term $2m\log|y|$ contributes
$-2m/y^2$. If $m=0$ the estimate extends through $0$ by continuity.
\end{proof}
\sub{Small cases}
As in \cite[Remark~3.1]{NZ}, when $r=0$, $P=(w^mY_m(1/w))^2$. Each zero $-a+ib$ occurs at least twice,
so $\R(P'/P)(ib)\ge2/a$ by stability. Thus $a\ge1$.
When $r\ge1$ and $N=1$ we have $P_{0,1}=w+2$.

\pg{A zero close to the axis forces a local maximum}
Assume $r\ge1$, $N\ge2$. List the zeros of $P$ with multiplicity as
$\alpha_j=-a_j+ib_j$. Choose a rightmost zero $\alpha_1=-a+ib$, so
$0<a=\min_j a_j$. Replacing it by its conjugate if necessary, take $b\ge0$.
Use the local coordinate $y=b+at$ and set
\[
 q_j(t)=\frac{a}{iy-\alpha_j},\qquad
 A(t)=\sum_j\R q_j(t),\qquad L(t)=\log |P(iy)|.
\]
The choice of $a$ gives $|q_j|^2=(a/a_j)\R q_j\le\R q_j$.
Since $q'_j=-i q_j^2$, we get
\begin{align}
 0<A(t)&\le2a,\qquad |(\R q_j)'|\le\R q_j,\qquad
 p(t):=\R q_1(t)=\frac1{1+t^2},\label{eq:budget}\\
 L''(t)&=\sum_j\R(q_j^2)
 =2\sum_j(\R q_j)^2-\sum_j |q_j|^2\ \ge\ 2p(t)^2-A(t).\label{eq:L}
\end{align}
The first bound uses \eqref{eq:W}. The identity for $L''$ follows by differentiating
$L'=\R(i\sum_j q_j)$.

\begin{prop}\label{peak}
If $a\le71/100$, then $b=0$ and $m\ge1$.
\end{prop}
\begin{proof}
Suppose $b>0$ or $m=0$. Put $h=3/10$. If $b>0$, the pair of conjugate
zeros at $y=0$ contributes $2/(1+(b/a)^2)\le 2a$, so $b/a>h$.
Thus $W(b+at)>0$ on $[-h,h]$, also when $m=0$.

By \eqref{eq:budget}, $|(A-p)'|\le A-p\le 71/50-p$. At both endpoints,
\[
 p(h)+|p'(h)|=\frac{100}{109}+\frac{6000}{11881}
 =\frac{16900}{11881}>\frac{71}{50}.
\]
It follows that $A'(-h)>0>A'(h)$. A maximum of $A$ on the interval
is therefore attained at some interior point $t_0$. There the positive function
$1-A/(2a)$ has a local minimum, as does its logarithm. Taking logarithms in
\eqref{eq:W} and differentiating twice in $t$ yields
\[
 a^2(\log W)''(b+at_0)\ge2L''(t_0)
 \ge 4\left(\frac{100}{109}\right)^2-2\cdot\frac{71}{50}
 >\left(\frac{71}{100}\right)^2.
\]
This contradicts Lemma~\ref{curv}.
\end{proof}
\noindent
The location of the maximum matters. At $t=0$ the derivative of the sum of
the other kernels need not vanish. The displacement to $t_0$ fixes the sign of
the second derivative of the logarithmic factor in \eqref{eq:W}.

\sub{Equivalent concavity argument}
In fact $2L''(t)>(71/100)^2$ throughout the interval by \eqref{eq:L}.
Thus $F(t)=\log(2a-A(t))$ satisfies
$F''(t)=a^2(\log W)''(b+at)-2L''(t)<0$. This contradicts
$F'(-h)<0<F'(h)$. The partial Lean formalization uses this version.

\pg{Real zeros and a coefficient identity}
For $N=m+r$ set $G_m(x)=e^{2x}P_{m,N-m}(-x)$. In this section $N$ is fixed.
The appendix derives
the following coefficient formula from the diagonal recurrence of Newton and Zeng.
\begin{equation}\label{eq:coef}
 \frac{G_m(x)}{G_m(0)}
 =\sum_{k=0}^{\infty} \frac{(2x)^k}{k!}
 \prod_{j=N+1}^{2N}\left(1-\frac{k}{2j}\right)
 \prod_{\ell=1}^{m}\left(1-\frac{k}{2\ell-1}\right).
\end{equation}
For $m\ge1$ the coefficients at $x$ and $x^2$ are $0$ and $-1/(2m-1)$.
Indeed the two products at $k=2$ telescope to $1/2$ and $-1/(2m-1)$.
Taking the second derivative of $\log G_m$ at zero and using
$G_m(x)=e^{2x}P(-x)$ gives
\[
                 \sum_j\alpha_j^{-2}=\frac{2}{2m-1}.
\]
If $a\le71/100$, Proposition~\ref{peak} makes $b=0$ and $m\ge1$.
Now \eqref{eq:L} at $t=0$ gives
\[
 \frac{2a^2}{2m-1}=a^2\sum_j\alpha_j^{-2}=L''(0)\ge 2-2a.
\]
For $m\ge2$ the left side is at most $2(71/100)^2/3$ and the right side
is at least $29/50$. Thus only $m=1$ remains.

\begin{lem}\label{real}
For $N\ge2$, $P_{1,N-1}(-t/\sqrt2)>0$ for every $0\le t\le1$.
\end{lem}
\begin{proof}
Define
\[
 B_N(k)=2^{k/2}\prod_{j=N+1}^{2N}\left(1-\frac{k}{2j}\right),\qquad
 T_N(t)=\frac{G_1(t/\sqrt2)}{G_1(0)}
       =\sum_{k\ge0}(1-k)B_N(k)\frac{t^k}{k!}.
\]
For real $0\le u<2N+2$, $\log B_N(u)$ is concave and vanishes at $0$ and $2$.
Hence $0<B_N(k)\le1$ for $2\le k<2N+2$. Also
\[
 B_N(2N+2)=0,\qquad B_N(4)=\frac{2(N-1)}{2N-1}.
\]
Subtract $(1-t)e^t=\sum_{k\ge0}(1-k)t^k/k!$. The difference has nonnegative
terms through $2N+2$, including $t^4/[8(2N-1)]$ at $k=4$.
With $K=2N+3$, this implies
\begin{equation}\label{eq:tail}
 T_N(t)-(1-t)e^t\ \ge\ \frac{t^4}{8(2N-1)}
       -t^4\sum_{k\ge K}(k-1)\frac{|B_N(k)|}{k!}.
\end{equation}
We bound the remaining sum separately because the product can change sign
after its first zero.

\noindent
For $s\ge0$ integral and $N<j\le2N$, the factor $|1-K/(2j)|$ is at most $1$.
Thus
\[
 |B_N(K+s)|\le 2^{(K+s)/2}\left(1+\frac{s}{2N+2}\right)^N
 \le 2^{(K+s)/2}e^{s/2}\le 2^{(K+s)/2}2^s.
\]
The resulting majorant for the summand in \eqref{eq:tail} has consecutive ratio
$2\sqrt2\,k/((k-1)(k+1))<1/2$ for $k\ge7$. Hence the sum is bounded by
\[
 \frac{2(K-1)2^{K/2}}{K!}<\frac1{8(2N-1)}.
\]
For the strict inequality multiply the left side by $8(2N-1)$.
At $N=2$ the result is $16\sqrt2/35<1$. When $N$ increases by one,
the ratio is
\[
 \frac{2N+1}{2N-1}\,\frac{2}{(K-1)(K+2)}<1.
\]
It follows that $T_N(t)>(1-t)e^t\ge0$ for $0<t\le1$, and $T_N(0)=1$.
Since $G_1(0)>0$ and the exponential is positive, this proves the claim.
\end{proof}
\noindent
Lemma~\ref{real}, the small cases and Proposition~\ref{peak} prove the strict bound
for every finite polynomial in Theorem~\ref{main}.

\section{Sharpness and the displacement of the extreme zero}
The fixed-$m$ limit in \cite[Theorem~6.2]{NZ}, already implies sharpness. The
coefficient formula also gives a rate. Uniformly on compact sets in $\mathbb C$,
\begin{equation}\label{eq:limit}
 T_N(t)=e^t\left(1-t+\frac{t^3}{16N}\right)+O(N^{-2}).
\end{equation}
Indeed, for $0\le k\le N^{1/3}$, expand the logarithm of $B_N(k)$ using
$\sum_{N<j\le2N}1/j=\log 2-1/(4N)+O(N^{-2})$ and
$\sum_{N<j\le2N}1/j^2=1/(2N)+O(N^{-2})$. This gives
\[
 \log B_N(k)=\frac{2k-k^2}{16N}+O\left(\frac{(1+k)^3}{N^2}\right),\qquad
 B_N(k)=1+\frac{2k-k^2}{16N}+O\left(\frac{(1+k)^4}{N^2}\right).
\]
The errors sum to $O(N^{-2})$ on each fixed disk. For larger $k$,
$|B_N(k)|\le(\sqrt{2e})^k$ by $|1-u|\le e^u$ for $u\ge0$ and
$\sum_{N<j\le2N}1/j\le1$. The factorial tails beyond $N^{1/3}$ are smaller
than any inverse power of $N$, also with any fixed polynomial weight.
Now $(1-k)(2k-k^2)=k(k-1)(k-2)$ proves \eqref{eq:limit}.

On a fixed small disk about $1$, Rouch\'e's theorem gives one simple zero
$t_N\to1$, real by conjugation. Equation \eqref{eq:limit} gives
$t_N=1+1/(16N)+O(N^{-2})$. Eventually $t_N/\sqrt2<71/100$, so
Proposition~\ref{peak} forces any rightmost zero to be real. Lemma~\ref{real}
and uniqueness near $1$ identify it as $-t_N/\sqrt2$. This proves the theorem.
\appendix
\pg{The diagonal recurrence and the product formula}
We include details to make the argument reproducible from the definition.
The diagonal recurrence, differential equation, Wronskian and homotopy
below are due to Newton and Zeng \cite[Eqs.~(2.4), (2.5), (1.6) and \S3]{NZ}.

\sub{Diagonal recurrence}
Put $\theta_n(w)=w^nY_n(1/w)$, $\phi_n(x)=e^x\theta_n(-x)$
and $D=x\,\dd/\dd x$. Direct coefficient comparison gives
\[
 \phi_{n+1}=(2n+1-D)\phi_n,\qquad
 \phi_{n+2}=(2n+3)\phi_{n+1}+x^2\phi_n .
\]
Set $\Phi_m(z)=\sum_{j\ge0}\phi_{m+j}(x)z^j/j!$ and
$H_m(z)=\Phi_m(z)\Phi_m(-z)$. Thus $G_m(x)=r![z^{2r}]H_m(z)$.
Summation gives
\[
 (1-2z)\Phi_{m+1}=(2m+1-D)\Phi_m,\qquad
 (1-2z)\Phi_{m+2}=(2m+3)\Phi_{m+1}+x^2\Phi_m .
\]
Apply $D$ to $\partial_z H_m=\Phi_{m+1}(z)\Phi_m(-z)-\Phi_m(z)\Phi_{m+1}(-z)$.
Substituting the two relations cancels the $x^2 H_m$ terms and gives
$(2m+1-D)\partial_z H_m=4zH_{m+1}$. Taking $[z^{2r-1}]$ yields
\begin{equation}\label{eq:diag}
              G_{m+1}=\tfrac12(2m+1-D)G_m \qquad (m<N).
\end{equation}

\sub{Initial value}
The first recursion gives $k![x^k]\phi_n(x)=\prod_{\ell=1}^n(2\ell-1-k)$.
Summing this identity in $n$ by the binomial theorem gives
$\Phi_0(z)=(1-2z)^{-1/2}\exp(x\sqrt{1-2z})$. Set $u=z^2$. Since
$(\sqrt{1-2z}+\sqrt{1+2z})^2=2+2\sqrt{1-4u}$,
\begin{align*}
 k![x^k]G_0(x)
 &= 2^kN![u^N]\frac{1}{\sqrt{1-4u}}
          \left(\frac{1+\sqrt{1-4u}}{2}\right)^{k/2}\\
 &=2^kN![v^N](1-v)^{k/2-N-1}
 =2^k N!\binom{2N-k/2}{N}.
\end{align*}
For the middle equality substitute $u=v(1-v)$ in the coefficient residue.
The Jacobian $1-2v$ cancels $\sqrt{1-4u}$. The binomial coefficient is
interpreted polynomially. Applying \eqref{eq:diag} gives
\[
 2^{-k} k![x^k]G_m(x)
 = 2^{-m}N!\binom{2N-k/2}{N}\prod_{\ell=1}^m(2\ell-1-k).
\]
At $k=0$ this is positive. Dividing by that value proves \eqref{eq:coef}.
The right side has degree $d=N+m$ in $k$ and leading coefficient $(-1/2)^d$.
Since $2^{-k}k![x^k](e^{2x}(-x)^j)=(-1/2)^j k(k-1)\cdots(k-j+1)$,
$P$ is monic of degree $d$.

\pg{The Wronskian and stability}
\sub{A polynomial Wronskian}
Write $f(w)=G_m(-w)=e^{-2w}P(w)$, $g(w)=f(-w)$ and
$D=w\,\dd/\dd w$. Both $f$ and $g$ satisfy
\[
 [D(D-4N-2)(D-2m-1)-4w^2(D-2N)]f=0 .
\]
Indeed, writing $f_k=[w^k]f$, substitution of \eqref{eq:coef} gives
$k(k-4N-2)(k-2m-1) f_k=4(k-2-2N) f_{k-2}$ for $k\ge2$ by
multiplying out, with no division at zero factors. The two initial equations
hold as well. In ordinary derivatives this is $f'''+p f''+q f'+s f=0$, with
\[
 p=-\frac{4N+2m}w,\qquad q=\frac{2m(4N+1)}{w^2}-4,\qquad s=\frac{8N}w .
\]
For $U=fg'-f'g$ and $V=f'g''-f''g'$ one obtains $U''=V-pU'-qU$
and $V'=-pV+sU$. Eliminating $V$ and inserting $p,q,s$ gives
\[
 (D-2m)(D-4N-1)(D-4N-2m-2)U=4w^2(D-2d)U .
\]
Here $U=4P(w)P(-w)-P'(w)P(-w)-P(w)P'(-w)$ is even and has leading
term $4(-1)^dw^{2d}$. The lowest exponent must be a root of the cubic on the left.
Only $2m$ is even and at most $2d$ among its three roots.
Writing $U=4(-1)^m w^{2m}\sum_{k=0}^N b_k(-w^2)^{N-k}$ gives $b_0=1$ and
\[
 k b_k=(N-k+1)(N+k)(r+k-\half)b_{k-1}.
\]
Hence $U(iy)=4W(y)>0$ for $y\ne0$. This implies $P(iy)\ne0$, also true
at $0$ by the constant term. Division gives \eqref{eq:W}.

\sub{Stability}
For $\R w\ge0$, $w\ne0$, the ratios $Y_{n+1}(1/w)/Y_n(1/w)$ have
positive real part by induction from $Y_0=1$, $Y_1=1+x$ and
$Y_{n+1}=(2n+1)xY_n+Y_{n-1}$. Thus $P_{N,0}=\theta_N^2$ is stable.
For $m<N$ consider the monic polynomials
\[
 H_\tau(w)=(w+m+\half)P(w)-\tfrac12\tau wP'(w),\qquad 0\le\tau\le1.
\]
By \eqref{eq:diag}, $H_1=P_{m+1,r-1}$. The imaginary part of
$H_\tau(iy)/P(iy)$ equals $y(1-\tfrac12\tau\R(P'/P)(iy))$, nonzero for
$y\ne0$ by \eqref{eq:W}. Also $H_\tau(0)>0$. The number of zeros in the right
half-plane stays constant by continuity. Descending from $m=N$ proves
stability of $H_0$ and therefore of $P$ at each step.

\section*{Verification and contributions}
The proof above is analytic. A separate Lean~4 formalization checks the local
exclusion argument under its stated hypotheses, the finite covariance bound,
a real-root inequality and the tail estimate. It does not formalize the full
theorem. An independent implementation of the defining sum in Python checked
the Wronskian, the Taylor coefficients through degree $4N+5$ and shifted
Routh arrays in exact arithmetic for the 860 pairs with $1\le N\le40$.

Mingon Kim set the research direction, checked and understood part of the proof,
and requested an investigation of a published open problem. OpenAI Codex selected the question, developed the
mathematical argument, searched the literature, wrote and ran the verification
code, and drafted the manuscript. The computational checks are supplementary.


\begin{thebibliography}{CGV}
\bibitem[CGV]{CGV} M. Chasse, L. Grabarek and M. Visontai,
\emph{Stable regions of Tur\'an expressions},
J. Approx. Theory \textbf{192} (2015), 144--155.
\href{https://doi.org/10.1016/j.jat.2014.12.002}{doi:10.1016/j.jat.2014.12.002}.
\href{https://arxiv.org/abs/1405.1638v2}{arXiv:1405.1638v2}.

\bibitem[KF]{KF} H. L. Krall and O. Frink,
\emph{A new class of orthogonal polynomials: The Bessel polynomials},
Trans. Amer. Math. Soc. \textbf{65} (1949), 100--115.
\href{https://doi.org/10.1090/S0002-9947-1949-0028473-1}{doi:10.1090/S0002-9947-1949-0028473-1}.

\bibitem[NZ]{NZ} T. Newton and J. Zeng,
\emph{Extended Tur\'an stability of Bessel polynomials via Wronskians and
generalized gamma convolutions}, preprint, December 2, 2026.
\href{https://arxiv.org/abs/2612.03642v1}{arXiv:2612.03642v1}.
See \href{https://arxiv.org/pdf/2612.03642v1\#page=12}{p.~12, following Eq.~(6.3)}.
\end{thebibliography}
\end{document}